\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{5,75,135}
\definecolor{teal}{RGB}{0,110,100}
\definecolor{rust}{RGB}{166,63,11}
\usepackage[unicode,colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
 pdftitle={Sharp bounds for regular control selections in small time},
 pdfsubject={Small-time local controllability and regular sections of the endpoint map},
 pdfauthor={Haibo Lu},
 pdfkeywords={analytic control systems, normal reachability, regular selections, endpoint map}]{hyperref}
\input{glyphtounicode}
\def\mapglyph#1#2{\pdfglyphtounicode{tfm:lmex10/#1}{#2}}
\def\mapdelimiters#1{%
 \mapglyph{parenleft#1}{0028}\mapglyph{parenright#1}{0029}%
 \mapglyph{braceleft#1}{007B}\mapglyph{braceright#1}{007D}%
 \mapglyph{radical#1}{221A}}
\mapdelimiters{big}\mapdelimiters{Big}\mapdelimiters{bigg}\mapdelimiters{Bigg}
\mapglyph{vextendsingle}{007C}\mapglyph{tildewide}{0303}
\mapglyph{summationtext}{2211}\mapglyph{summationdisplay}{2211}
\mapglyph{integraltext}{222B}\mapglyph{integraldisplay}{222B}
\mapglyph{parenlefttp}{239B}\mapglyph{parenleftex}{239C}\mapglyph{parenleftbt}{239D}
\mapglyph{parenrighttp}{239E}\mapglyph{parenrightex}{239F}\mapglyph{parenrightbt}{23A0}
\mapglyph{bracelefttp}{23A7}\mapglyph{braceleftmid}{23A8}\mapglyph{braceleftbt}{23A9}
\mapglyph{bracerighttp}{23AB}\mapglyph{bracerightmid}{23AC}\mapglyph{bracerightbt}{23AD}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\cU}{\mathcal U}
\newcommand{\clB}{\overline B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ri}{\operatorname{ri}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\papertitle}{Sharp bounds for regular control selections in small time}
\title[Regular control selections in small time]{\papertitle}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{January 4, 2027}
\subjclass[2020]{Primary 93B05, 93C10}
\keywords{Small-time local controllability, endpoint map, normal reachability, regular selection}

\begin{document}
\begin{abstract}
We answer a question of Boarotto on analytic control-affine systems at a rest
point with compact convex control set containing zero. Small-time local
controllability gives exact sections of the endpoint map on positive-radius
balls about zero, with no growth assumption on reachable neighborhoods. In dimension
$n$, one target-independent control followed by $n$ equal intervals of
constant control suffices. On each such interval a single amplitude varies
analytically with the target. The directions work at every sufficiently
small time $T$. The sharp universal bound $P$ on both pieces and
references per piece in Boarotto's definition is $\lceil\sqrt{n+1}\rceil$.
We use the available radius to bound polynomial reference degrees and
the first two derivatives of coefficients and dilations. In Jin's example,
fix $P\ge3$ and bound reference norms by $\sqrt2$. Even allowing arbitrarily
small balls about zero, the optimal derivative bound and, for polynomial
references, the optimal maximum degree have logarithms of order $1/T$.
\end{abstract}
\maketitle

\section{The selection problem}\label{sec:intro}

How much of a short control must change when its endpoint changes?
Boarotto \cite[\S11(11), p.~40]{Bo} asks whether an exact continuous
selection with bounded regular complexity exists even when the reachable
neighborhoods shrink faster than every power of time. We answer yes.
In state dimension $n$, only $n$ scalar amplitudes on disjoint intervals
need to vary. All interval lengths can be chosen in advance.

We use the hypotheses~(S) of \cite[\S\S1.1, 1.3]{Bo}. Consider
\begin{equation}\label{eq:system}
 \dot z=F(z,u)=f_0(z)+G(z)u,\qquad
 G=(f_1,\ldots,f_m),\qquad u\in U\subset\R^m .
\end{equation}
The fields are real analytic near $0\in\R^n$, $n\ge1$, and $f_0(0)=0$.
The set $U$ is compact and convex, with $0\in U$. We also give a version
for $C^2$ fields. Controls in $\cU_T$ are measurable $U$-valued functions on
$[0,T]$, identified almost everywhere, with the $L^1$ topology.
Write $E_T(x,u)$ for the endpoint of the absolutely continuous solution
starting at $x$, and $E_T(u)=E_T(0,u)$. Let $A_T$ be the set reached from
zero at times at most $T$. Small-time local controllability (STLC) at zero
means $0\in\operatorname{int}A_T$ for every $T>0$. It suffices to check
small $T$. Waiting \emph{before} a motion gives $A_T=E_T(\cU_T)$ for such $T$.

\subsection{Regular families and the two counts}\label{sec:def}
The distinction between a reference control and a constant arc is essential.
We recall the full parameterization, allowing separate counts $k$ and $b$
to see how each enters the result.

\begin{definition}[{\cite[Definition 5.1]{Bo}}]\label{def:regular}
Fix $V\ge\max\{1,\max_{u\in U}|u|\}$. Let $0<T\le1$ and let $D\subset\R^s$
be compact and convex with nonempty interior. A regular family
$\Xi:D\to\cU_T$ with $k$ pieces and $b$ references per piece has data
\[
 h_i\in[0,T],\quad v_{ij}\in L^\infty(0,h_i;\R^m),\quad
 \norm{v_{ij}}_\infty\le V,\quad
 \theta_i\in C^2(D;\R^b),\quad \lambda_i\in C^2(D;[0,1])
\]
for $1\le i\le k$, $1\le j\le b$. For each $\beta\in D$ one requires
\begin{equation}\label{eq:reg}
 u_i(\beta)=\sum_{j=1}^b\theta_{ij}(\beta)v_{ij}\in U
 \quad\text{a.e. on }[0,h_i],\qquad
 \sum_{i=1}^k\lambda_i(\beta)h_i=T .
\end{equation}
The $i$th piece runs $u_i(\beta)$ at reference time $s/\lambda_i(\beta)$
for $0\le s\le\lambda_i(\beta)h_i$. It is empty if this length vanishes.
Concatenating in order gives $\Xi(\beta)$. Its size is
\[
 S(\Xi)=\max_{\substack{1\le i\le k\\ j=1,2}}
 \big\{1,\ \sup_D|D^j\theta_i|,\ \sup_D|D^j\lambda_i|\big\}.
\]
Here $C^2$ means $C^2$ on the interior with continuous extension of the
function and its derivatives through order two to $D$. Boarotto takes $k=b=P$, allowing padding by empty
pieces and zero references.
\end{definition}

Write $B_r$ and $\clB_r$ for the open and closed Euclidean balls about zero.
The question asks for $P$ independent of $T$ and, for every sufficiently
small $T>0$, some $\rho(T)>0$ and a regular family on $\clB_{\rho(T)}$
with $E_T\circ\Xi_T=\Id$. The references and their durations are fixed
as the target varies. They may depend on $T$. There is no requirement
$\Xi_T(0)=0$.

For comparison, a section of type $(Q,Q')$ in \cite[Definition 5.7]{Bo}
has fixed $P$, $Q,Q'\ge1$ and $a,T_*\in(0,1]$, and works on
$\clB_{aT^Q}$ with $S(\Xi_T)\le a^{-1}T^{-Q'}$ for $0<T\le T_*$.
By \cite[Theorem B]{Bo}, under (S) existence of some such type is
equivalent to the polynomial ball property
\[
 \text{(PB)}\qquad B_{cT^N}\subset A_T\qquad(0<T\le t_0)
\]
for some $c,t_0>0$ and positive integer $N$. Theorem~A there constructs
the section under (PB). Theorem~C gives separate jet conditions for
persistence of balls and of sections.
Question~(11) retains the count and finiteness of the size at each $T$.
Indeed under a fixed count the size is at least of order $1/T$
by \cite[discussion after Definition 5.7]{Bo}.

\subsection{Results}\label{sec:results}
For a profile $p:[0,1]\to\R^m$, write $p[h](s)=p(s/h)$ on
$[0,h]$, $h>0$. A star denotes concatenation in chronological order.
We give the selection for pairs of nearby states.

\begin{theorem}\label{thm:selection}
Suppose \eqref{eq:system} is STLC at zero under (S).
Fix any $\alpha_0,\ldots,\alpha_n>0$ with sum one.
There exist $U$-valued polynomial profiles $p_1,\ldots,p_n$ on $[0,1]$
and $T_*>0$ with the following property. For each $0<T\le T_*$ there
are a $U$-valued polynomial $p_{0,T}$ on $[0,1]$, a number $\rho(T)>0$
and a real-analytic map $a_T$ into $(0,1)^n$ on a neighborhood of
$\clB_{\rho(T)}\times\clB_{\rho(T)}$ such that the control
\begin{equation}\label{eq:section}
 \Xi_T(x,y)=p_{0,T}[\alpha_0 T]*
  \big(a_{T,1}(x,y)p_1[\alpha_1 T]\big)*\cdots*
  \big(a_{T,n}(x,y)p_n[\alpha_n T]\big)
\end{equation}
satisfies $E_T(x,\Xi_T(x,y))=y$ there. The section is analytic
as a map into $L^\infty$. If $\alpha_1=\cdots=\alpha_n$, one may take
$p_1,\ldots,p_n$ to be constant vectors in the relative interior of $U$.

With $C^2$ fields in place of analytic fields, \eqref{eq:section} holds
with $C^2$ dependence on $(x,y)$ and polynomial profiles on all
$n+1$ intervals that may depend on $T$.
\end{theorem}

The degree of $p_{0,T}$ may grow without bound. The fixed intervals
in \eqref{eq:section} allow several profiles with disjoint supports
to be used in one piece of Definition~\ref{def:regular}.

\begin{theorem}\label{thm:count}
Fix positive integers $k,b$. Consider the assertion that \emph{every}
STLC system of dimension $n$ under (S), with arbitrary input dimension
and control set as in (S), admits exact regular sections with at most
$k$ pieces and $b$ references per piece. The sections are required
on some $\clB_{\rho(T)}$, $\rho(T)>0$, at each sufficiently small
$T>0$. This universal assertion holds if and only if
\begin{equation}\label{eq:kb}
 kb\ge n+1 .
\end{equation}
In particular the least universal $P$ in \cite[Definition 5.1]{Bo} is
$\lceil\sqrt{n+1}\rceil$. The same bounds hold in the $C^2$ class.
\end{theorem}

The section can also use just one piece with $n+1$ polynomial
references on the whole interval. Theorem~\ref{thm:quant} gives bounds
on degree and size in terms of a radius available in the first interval,
however small that radius is.

In the construction by grouping \eqref{eq:section}, all but one of the
references, normalized to $[0,1]$, can be fixed across horizons under (S).
The exception is necessary in general. In the five-dimensional system
of Jin \cite{Jin}, confining all normalized profiles to one fixed
finite-dimensional space $W$ requires at least $c_W/T$ pieces to cover
any ball of positive radius about zero. Some such space suffices with
$C/T$ pieces.

For Jin's system, fix bounds on the numbers of pieces and references
per piece and on the reference norms. The size of every exact regular
section must then grow at least exponentially in $1/T$, even on
arbitrarily small balls about zero. The proof uses the derivative
at the central target and allows every possible return there. If the
references are polynomials, their maximum degree must also grow at least
exponentially in $1/T$. For each fixed $P\ge3$ and $V=\sqrt2$,
Theorem~\ref{thm:fixed} gives matching upper bounds in logarithmic order.

\subsection{Normal returns and earlier work}\label{sec:earlier}
Normal self-reachability \cite{Suss,Gr} already gives the
qualitative answer. Boarotto \cite[\S1.7 and Remark 8.7]{Bo}
interprets his Theorem~A as a quantitative form of this property. A normal return is a finite concatenation
of constant controls returning to the starting point, with positive
durations at which the endpoint has rank $n$ in the durations.
Grasse \cite[abstract]{Gr} gives arbitrarily short normal returns
in the real-analytic STLC setting. See also \cite[Definition 4.4 and
Theorem 4.5]{Jaf} for the duration formulation. In such a return of
length less than $T$, vary $n$ independent durations, fixing the rest.
The inverse function theorem gives these durations as functions of the
target. Wait at zero at the start for the time left over. Each of the
at most $n+1$ intervening or exterior fixed subwords is one reference
control. This already gives a bound of $2n+2$ pieces including the wait,
regardless of the number of switches inside the fixed subwords.

This distinction matters already in the polynomial regime. Agrachev
\cite[\S1.1(c)]{Agr} counts switches in a finite family with total
duration strictly below $T$. In two three-dimensional examples of
Lu \cite[Theorems 1.1--1.2]{Switch}, the least such count has order
$T^{-2}$, and allowing constant convex combinations still requires
order $T^{-1/2}$. In a different three-dimensional example,
Boarotto \cite[Theorems 8.3 and 8.5]{Bo} counts constant pieces
with values in a square or at its vertices.

Theorem~\ref{thm:selection} uses a different choice of parameters.
We show that the derivatives obtained by multiplying whole controls
by a scalar, transported back to the initial state, span $\R^n$ even
when their endpoints must lie in a prescribed neighborhood of zero.
In the reversed dynamics we can then add one independent amplitude
on each successive interval. The forward STLC assumption supplies
one control reaching the endpoint of that reversed motion. We fix this
control and vary the amplitudes to steer from there.

This use of a nonsingular return is related to Coron's return method
\cite[\S1, (1.3)--(1.4)]{Coron}. Sontag \cite[Proposition 5.1]{Sontag}
obtains polynomial inputs near a transfer that is already nonsingular
in piecewise constant input values, with Euclidean input space.
Lu \cite[Lemma 9.1]{Lie} uses reversal and analytic amplitude scaling
for regular loops under scalar smooth STLC with arbitrarily small
Sobolev budgets. We impose the given pointwise constraint throughout,
including when zero lies on the relative boundary of $U$.

There is a separate obstruction to choosing the zero input at the center.
Marbach \cite[Definitions 4.1, 4.16 and Problem 4.17]{Mar}, also
\cite{Clopen}, asks for such a continuous choice of scalar null controls
under an integral budget. See He \cite[Theorems 1--2]{He} and
Lu \cite[Theorem B]{Null} for counterexamples. In the latter
five-state example the individual null controls can satisfy
$\norm u_\infty\le T$ on a ball of radius $cT^{8104}$ at small $T$,
yet no continuous choice through the zero control exists even on a
specified ray. Reversing time and negating both fields therefore gives
an STLC system with $U=[-1,1]$ for which a based forward selection
is impossible. Time reversal preserves the $L^1$ distance and the
zero control. For each $1\le p\le\infty$, Lu \cite[Theorem F]{Null}
also obtains unbased continuous choices under local null controllability
with arbitrarily small $L^p$ budgets. The choices in Theorem~\ref{thm:selection} are required to stay in $U$.

\par\noindent\textbf{Organization.}
Section~\ref{sec:rank} derives the spanning property from STLC.
Section~\ref{sec:construct} uses it to prove Theorem~\ref{thm:selection}.
Section~\ref{sec:counts} proves the sharp count and recovers the order
of concatenation in Boarotto's Theorem~A. Section~\ref{sec:quant}
estimates how the construction depends on the available ball.
Section~\ref{sec:jin} gives the obstructions and matching constructions
for Jin's system.

\par\noindent\textbf{Conventions and notation.}
Norms on finite-dimensional spaces are Euclidean and operator norms.
The relative interior $\ri U$ is taken in $\spn U$, since $0\in U$.
An input in the reversed dynamics acts through $-F(z,u)$.
Time reversal changes the order and orientation of control profiles
and leaves their values in $U$.

\section{From short motions to independent amplitude variations}\label{sec:rank}

We first work with $C^2$ fields. Set $X_v=-F(\cdot,v)$ for the reversed
dynamics. For a control $w$ on $[0,h]$, let $R_w(x)$ denote its reversed
system endpoint from $x$. The same control in the opposite order,
$\check w(s)=w(h-s)$, gives the local inverse of $R_w$ under
\eqref{eq:system}. We will use derivatives of $R_w$ in the initial state
and of $R_{a w}$ in the scalar $a$.

\subsection{Local flows and approximation}\label{sec:flow}
We record the facts needed to pass from measurable controls to polynomial
profiles without losing rank. The calculations take place in a fixed
neighborhood of zero. The affine expression for $F$ defines the equation
also for bounded values just outside $U$ when taking derivatives.

\begin{lemma}\label{lem:flow}
For all sufficiently short times, the flow maps of either sign from
a smaller neighborhood of zero exist for all controls of $L^\infty$
norm at most $2V$.
They are $C^2$ in the initial state, and their first state derivatives
are invertible. On a fixed interval they depend continuously in $C^1$
on $L^1$ changes of the control under this bound. The vector
\begin{equation}\label{eq:pull}
 P_w(x)=(D_xR_w(x))^{-1}
              \left.\frac{\partial}{\partial a}R_{a w}(x)\right|_{a=1}
\end{equation}
is continuous in $(x,w)$ for $w\in\cU_h$. For fixed normalized bounded
profiles, endpoints are $C^2$ in the coefficients of finite linear
combinations, interval lengths and initial state. For analytic fields
this dependence is real analytic,
including at zero lengths.
\end{lemma}

\begin{proof}
Choose a closed ball inside the common domain of the fields. On this ball
and for $|v|\le 2V$ let $M,L$ bound $|F|,|D_z F|$. Restrict starting points
to a concentric ball of half the radius. Take the time bound so that
$Mh$ is smaller than the remaining radius and $Lh<1/2$.
The integral equation is a contraction on continuous paths in the larger
ball. For a fixed normalized profile $p$ one can write it on $[0,1]$
with integrand $\pm h F(z(s),ap(s))$, or with $ap(s)$ replaced by
a finite linear combination of bounded profiles. The operator is $C^2$
in the path and parameters by uniform Taylor estimates on the ball.
The derivative in the path has norm less than one, so differentiating the
fixed point equation gives $C^2$ dependence. Equivalently, apply the
implicit function theorem to the path minus its integral equation.
Concatenation gives the same assertion for a finite list, with total
absolute length sufficiently small. For analytic fields, extend the
convergent power series at zero to a complex neighborhood, decreasing
the ball and time bound if necessary. On smaller complex neighborhoods
of the parameters the same iterations converge uniformly by contraction.
Their holomorphic dependence, preserved by integration and uniform
limits, gives the analytic assertion.

Along a reverse trajectory $z$ from $x$, let $Y(s)$ solve
\[
 Y'=D X_{w(s)}(z(s))Y,\qquad Y(0)=I .
\]
Then $Y(h)=D_xR_w(x)$. Solving $Z'=-Z D X_{w(s)}(z(s))$, $Z(0)=I$,
gives $ZY=I$. Differentiating in $a$ and using variation of constants
gives
\begin{equation}\label{eq:radial}
 P_w(x)=\int_0^h Y(s)^{-1}\big(X_{w(s)}-X_0\big)(z(s))\dd s.
\end{equation}
In fact $\partial_a X_{a w(s)}=X_{w(s)}-X_0$ by affinity.
For two initial states and controls, subtraction of the state equations
and Gronwall's inequality bound the uniform state difference by
$C(|x-\tilde x|+\norm{w-\tilde w}_1)$. The $L^1$ difference of the two
matrix coefficients satisfies the same bound by bounded second derivatives.
Applying Gronwall to $Y,Z$ and using \eqref{eq:radial} proves the stated
continuity. The forward sign gives the same estimates.
\end{proof}

For use with Lemma~\ref{lem:flow}, every measurable $U$-valued control
on a bounded interval is an $L^1$ limit of piecewise constant $U$-valued
controls. Indeed, averages over a uniform partition belong to $U$ by
closed convexity. The averaging operators are $L^1$ contractions and
converge to the identity on continuous functions, hence on $L^1$.
One may also approximate by polynomials taking values in $\ri U$.
Interpolate each step function linearly over small intervals about its
jumps. Mix in a small positive fraction of one fixed point of $\ri U$.
This gives a continuous map into $\ri U$, since the same mixture with
a relative ball about that point lies in $U$. Its Bernstein polynomials
on the normalized interval are convex combinations of its values and
converge uniformly. These approximations have norm at most $V$.

\subsection{Short words for the reverse dynamics}\label{sec:word}
Retain the local bounds $M,L$ for $|F|,|D_zF|$ from
Lemma~\ref{lem:flow}. A word $v_1,\ldots,v_J\in U$ has duration map
\[
 \Psi(t)=\e^{t_J X_{v_J}}\circ\cdots\circ\e^{t_1 X_{v_1}}(0),
 \qquad t_i>0 .
\]
We need only a word of full rank somewhere, without requiring it to
return. We give a local proof to account for measurable controls. The
maximal-rank argument is related to the analytic duration argument in
\cite[Lemma 2.3]{Null} and to the use of unrestricted control
derivatives in \cite[\S15.3]{Null}.

\begin{lemma}\label{lem:word}
Under forward STLC, for every $\delta>0$ there is a word for the reverse
dynamics with $\sum_i t_i<\delta$ and $\rank D\Psi(t)=n$.
\end{lemma}

\begin{proof}
Let $r(h)$ be the maximum rank for arbitrary finite words of positive
total duration less than $h$. This integer is nondecreasing in $h$ and
is constant, say $r$, for all sufficiently small $h>0$. Fix such an $h$
in the range of Lemma~\ref{lem:flow}. The forward set $A_{h/3}$ contains
a ball about zero. Since the displacement of a word of length in time
$d$ is at most $Md$, we can take a rank-$r$ word at $t^*$ with
$\sum_i t_i^*<h/3$ and $\Psi(t^*)\in A_{h/3}$. Here we used the same
maximum rank at arbitrarily short times.

Choose a forward control from zero to $\Psi(t^*)$ in time $h/3$.
Running it backwards under $-F$ gives a fixed map $\Gamma$ taking
$\Psi(t^*)$ to zero. Its derivative is invertible. Vary $r$ independent
durations of the word near $t^*$, keeping the others fixed. The image
under $\Gamma\circ\Psi$ is locally an embedded $C^2$ patch $M_0$
of dimension $r$ through zero. Indeed, projection onto $r$ suitable
state coordinates is a local diffeomorphism of this parameter slice.
For $r=0$ take $M_0=\{0\}$.

For every $v\in U$ the map
\begin{equation}\label{eq:append}
 (t,s)\longmapsto \e^{s X_v}\big(\Gamma(\Psi(t))\big)
\end{equation}
on the slice has rank at most $r$ at $s=0$ for all $t$ near $t^*$.
To see this, approximate the control of $\Gamma$ in $L^1$ by finite
step controls of the same duration. For $0<s<h/3$ and $t$ sufficiently
close to $t^*$, each approximating map is a restriction of a word of
total duration less than $h$. Its rank is at most $r$. The bound passes
to \eqref{eq:append} by $C^1$ convergence in the state variable of the
middle flow, and then to $s=0$ by continuity, since all minors of
order $r+1$ vanish.

The $t$ columns span the tangent space of $M_0$, so the extra column
$X_v$ is tangent along $M_0$ for every $v$. This holds also for $-X_v$.
In a $C^2$ chart flattening $M_0$ to $\{z''=0\}$ the normal component
of the forward field is bounded by $C|z''|$, uniformly in $v$ by
compactness. All sufficiently short trajectories from zero stay in the
chart. Gronwall's inequality keeps them on $M_0$, contradicting forward
STLC if $r<n$.
\end{proof}

\subsection{What a single scalar amplitude can change}\label{sec:one}
Formula~\eqref{eq:pull} compares variations at different endpoints in
the same vector space. We show that on one prescribed interval a finite
list of profiles offers a basis of possible variations.

\begin{lemma}\label{lem:one}
Assume STLC at zero. Let $h>0$ be sufficiently small and $O$ any open
neighborhood of zero. There exist $n$ controls $w_1,\ldots,w_n$ of duration $h$, polynomial
in normalized time with values in $\ri U$, and a neighborhood $O'$ of
zero such that, for every $x\in O'$,
\[
 R_{w_i}(x)\in O\quad(1\le i\le n),\qquad
 P_{w_1}(x),\ldots,P_{w_n}(x)\ \text{form a basis of }\R^n .
\]
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:word} to choose a full-rank word $w$ of duration
$d<h$ from zero. Denote its trajectory and state derivative by $z,Y$.
For $0\le s\le d$ let $w^s$ follow $w$ up to $s$ and then use zero up
to time $h$. We can make $d$ so small that all $R_{w^s}(0)$ lie in $O$,
since $|z(s)|\le Md$ and the remaining zero-input flow fixes zero and
has Lipschitz constant at most $\e^{Lh}$. By \eqref{eq:radial},
\begin{equation}\label{eq:primitive}
 P_{w^s}(0)=\int_0^s B(t)\dd t,\qquad
 B(t)=Y(t)^{-1}\big(X_{w(t)}-X_0\big)(z(t)).
\end{equation}
The upper limit is $s$ even though the zero-input flow after $s$ may
move the state.

On the $j$th arc the vector $K_j=Y(t)^{-1}X_{v_j}(z(t))$ is constant.
Indeed the derivatives of the two factors cancel. Extending that arc
infinitesimally adds its terminal velocity, transported by the following
arcs, so the $j$th duration column of the word is $Y(d)K_j$.
Thus the $K_j$ span $\R^n$. The function $Y^{-1}X_0(z)$ is continuous
and starts at zero. Hence $B(0+)=K_1$ and the jumps of $B$ are
$K_{j+1}-K_j$.

Any covector annihilating all the primitives in \eqref{eq:primitive}
annihilates $B$ inside each arc by differentiation. By the one-sided
limits it annihilates $K_1$ and all the successive differences, so it
vanishes. Select $n$ prefixes whose vectors in \eqref{eq:primitive}
are independent. The polynomial approximations of Section~\ref{sec:flow}
preserve independence and membership of the endpoints in $O$ if they
are sufficiently close in $L^1$. Continuity in $x$ then gives $O'$.
\end{proof}

\section{A section with prescribed interval lengths}\label{sec:construct}

We use Lemma~\ref{lem:one} on the last $n$ intervals, going backwards
from the desired equilibrium. The first interval in forward time is
reserved for reaching the resulting point. Its reachable neighborhood
can be as small as the system requires.

\subsection{Selecting one profile on each interval}\label{sec:blocks}
Fix the proportions in Theorem~\ref{thm:selection}. For normalized
profiles $p=(p_1,\ldots,p_n)$ and $a\in\R^n$, write
\[
 W_T(a)=(a_1p_1[\alpha_1 T])*\cdots*(a_np_n[\alpha_n T]),\qquad
 H_T(a,z)=E_{(1-\alpha_0)T}(z,W_T(a)).
\]
Let $R_T(a)=R_{\check W_T(a)}(0)$, where the check reverses the whole
control. In particular the reverse dynamics use interval $n$ first,
ending with interval $1$. Both endpoint maps depend on $p$.
For the $U$-valued profiles used below, we take these maps on the
local domains given by Lemma~\ref{lem:flow}, with $T$ small,
$z$ near zero and $a$ in a neighborhood of $[0,1]^n$.

\begin{lemma}\label{lem:blocks}
Assume STLC at zero. For each small $T>0$ and each open neighborhood
$O$ of zero one can choose polynomial profiles $p_i:[0,1]\to\ri U$ such that
\begin{equation}\label{eq:select}
 R_T(\mathbf 1)\in O,\qquad
 \det D_a R_T(\mathbf 1)\ne0,\qquad \mathbf 1=(1,\ldots,1).
\end{equation}
\end{lemma}

\begin{proof}
Set $O_0=O$. In order $i=1,\ldots,n$, apply Lemma~\ref{lem:one} with
duration $\alpha_i T$ and output neighborhood $O_{i-1}$. Obtain an
input neighborhood $O_i$ of zero and a list of $n$ controls for that
interval. Every control on the list maps $O_i$ into $O_{i-1}$ under
the reverse dynamics, and their vectors \eqref{eq:pull} form a basis
at each point of $O_i$.

Now choose from the lists in order $n,n-1,\ldots,1$. At the start
of interval $i$ let $x\in O_i$ be the current state and $S\subset\R^n$
the image of its derivative in the amplitudes chosen so far, evaluated
at one. Initially $x=0$ and $S=\{0\}$. If $\dim S=n-i$, choose a
control $w$ on the list with $P_w(x)\notin S$. After applying this
control the state belongs to $O_{i-1}$ and the new derivative image is
\begin{equation}\label{eq:increase}
 D_x R_w(x)\big(S+\R P_w(x)\big).
\end{equation}
Indeed the chain rule transports the earlier columns by $D_xR_w(x)$,
and the new column is $D_xR_w(x)P_w(x)$. Since $P_w(x)\notin S$,
the sum $S+\R P_w(x)$ has dimension $\dim S+1$. The invertible map
$D_xR_w(x)$ preserves this dimension in \eqref{eq:increase}.
Set $p_i$ to be the time reversal of $w$ normalized to $[0,1]$.
After the last choice the image has dimension $n$, as required.
\end{proof}

\subsection{Constant controls on equal intervals}\label{sec:equal}
For analytic systems we can pass from many equal steps to just $n$.
The point is to obtain rank in one scalar per step at the specified
initial state. In the literature on sampling, accessibility may refer
to the orbit of the sampled system \cite[Definitions 5.3--5.4 and
Theorem 7]{Sample}. The $n$-step test in \cite[Theorem 8]{Discrete}
concerns generic accessibility, with the initial state also generic.

\begin{lemma}\label{lem:equal}
Assume (S), STLC and $\alpha_1=\dots=\alpha_n$.
For arbitrarily small $T_1>0$ there exist constant profiles
$p_i\in\ri U$ for which $\det D_a R_{T_1}(\mathbf 1)\ne0$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:blocks} at a small time $T_0$.
Approximate each of the $n$ profiles by its averages on $m_0$
equal subintervals. The averages lie in $\ri U$ since each profile
has compact image there. For large $m_0$ the rank is still $n$ by
Lemma~\ref{lem:flow} and the chain rule. Thus we have $L=nm_0$
steps of length $h=\alpha_1T_0/m_0$ with rank $n$ even when the
amplitudes in each group of $m_0$ steps agree.

Let $\Phi_j(v,a)$ be the endpoint from zero after $j$ reverse
steps of length $h$, using successive constant inputs $a_i v_i$.
Here $v\in(\ri U)^j$, and $a\in I^j$ for an open interval $I$
containing $[0,1]$ with $I\subset(-2,2)$. The maps are analytic
on these connected open sets, taking $v_i$ in $\spn U$.
Let $r_j$ be the maximum rank of $D_a\Phi_j$. Thus $r_0=0$ and
$r_L=n$. Appending one fixed step preserves independence of earlier
columns, so $r_{j+1}\ge r_j$.

Suppose $r_j=r_{j+1}=r<n$ with $j+2\le L$. Choose directions and
amplitudes achieving $r_j$. The rank stays $r$ on a product of open
neighborhoods. For any such directions $v$ and any $v_0\in\ri U$,
prepend a step with amplitude $b$. At $b=0$ the new map restricts to
\[
 \Phi_{j+1}((v_0,v),(0,a))=\Phi_j(v,a)
\]
because zero input fixes the initial state. For fixed directions
the rank in $(b,a)$ is at most $r$ and the restriction to $b=0$
already has rank $r$. Locally near this slice there is consequently
a smooth $\widetilde a(b,a)$ with
\[
 \Phi_{j+1}((v_0,v),(b,a))=\Phi_j(v,\widetilde a(b,a)).
\]
Indeed the constant rank theorem gives a local image of dimension $r$,
and varying $r$ independent coordinates on the slice gives a local
inverse on that image. For $r=0$ the map is locally constant.

Append one more step, keeping its direction fixed and varying its
amplitude. By the factorization the rank in the $j+2$ amplitudes
is at most $r$ locally, since the resulting map factors through
$j+1$ steps. All minors of order $r+1$ vanish identically, first by
analyticity in the amplitudes and then in the directions, since the
middle $j$ directions varied over an open set. Thus $r_{j+2}=r$.
Iteration contradicts $r_L=n$. As $r_j\le j$, we must have $r_n=n$.

By analyticity one can attain $r_n$ with all amplitudes in $(0,1)$.
Absorb these nonzero factors into the directions, which keeps them
in $\ri U$ and preserves rank at unit amplitudes. Reversing the list
gives the constant forward profiles at horizon $T_1=h/\alpha_1$.
\end{proof}

\subsection{Keeping the profiles as the horizon changes}\label{sec:fix}
For analytic fields, two one-variable arguments allow us to choose the
profiles before we know the size of the reachable neighborhood at time
$\alpha_0T$. The first varies time and the second varies all amplitudes
together.

\begin{lemma}\label{lem:common}
Assume (S) and STLC. There are fixed polynomial profiles
$p_1,\ldots,p_n$ in $\ri U$ and $T_*>0$ such that for every $0<T\le T_*$ and every open
neighborhood $O$ of zero there exists $c\in(0,1)$ with
\begin{equation}\label{eq:scaled}
 R_T(c\mathbf 1)\in O,\qquad \det D_a R_T(c\mathbf 1)\ne0.
\end{equation}
\end{lemma}

\begin{proof}
Choose the profiles once at a sufficiently small $T_1>0$ by
Lemma~\ref{lem:blocks}, or by Lemma~\ref{lem:equal} for equal intervals.
Lemma~\ref{lem:flow} gives analyticity of
\begin{equation}\label{eq:det}
 \Delta(T,c)=\det D_a R_T(c\mathbf 1)
\end{equation}
on a neighborhood of $[0,T_1]\times[0,1]$. The determinant uses
$n$ \emph{separate} amplitude derivatives before the substitution
$a=c\mathbf 1$. Since $\Delta(T_1,1)\ne0$, the analytic function
$\Delta(\,\cdot\,,1)$ has at most a finite-order zero at $T=0$.
Thus $\Delta(T,1)\ne0$ for all sufficiently small $T>0$.
At each such $T$ the same argument for $\Delta(T,\,\cdot\,)$ gives
$\Delta(T,c)\ne0$ for every sufficiently small $c>0$, with a threshold
allowed to depend on $T$. Finally $R_T(0)=0$ because $X_0(0)=0$.
This proves \eqref{eq:scaled}.
\end{proof}

\subsection{Closing the return and inverting the amplitudes}\label{sec:inverse}
For every admissible choice of amplitudes near the one used to close
the return, the inverse-flow identity is
\begin{equation}\label{eq:identity}
 H_T(a,R_T(a))=0 .
\end{equation}
We will choose $a^*$ so that $z_*=R_T(a^*)$ is reachable from zero
by a control $w$ on the first interval. As the target $y$ varies we
will keep $w$ fixed and choose $a=a(y)$ to solve $H_T(a,z_*)=y$
(Figure~\ref{fig:inverse}).

\begin{proof}[Proof of Theorem~\ref{thm:selection}]
Take an open ball $O$ about zero in $A_{\alpha_0T}$.
In the analytic case use Lemma~\ref{lem:common} with $a^*=c\mathbf 1$.
In the $C^2$ case start with Lemma~\ref{lem:blocks}. Since the images
of the finitely many profiles are compact subsets of $\ri U$, we may
replace each $p_i$ by $(1+\varepsilon)p_i$ for some small $\varepsilon>0$
and take $a^*=(1+\varepsilon)^{-1}\mathbf 1$. This preserves the motion
and multiplies each derivative column by $1+\varepsilon$. Thus in
both cases
\[
 a^*\in(0,1)^n,\qquad z_*=R_T(a^*)\in O,\qquad D_a R_T(a^*)\text{ is invertible}.
\]
Fix a forward control $w$ of length $\alpha_0T$ from zero to $z_*$.
It exists by the choice of $O$ and initial waiting.
Differentiation of \eqref{eq:identity} yields
\begin{equation}\label{eq:key}
 D_a H_T(a^*,z_*)=-D_z H_T(a^*,z_*)\,D_a R_T(a^*).
\end{equation}
Both factors on the right are invertible. The implicit function theorem
gives $a=A(z,y)\in(0,1)^n$ on a product neighborhood
$O_z\times O_y$ of $(z_*,0)$, satisfying
\[
 H_T(A(z,y),z)=y,\qquad A(z_*,0)=a^* .
\]
Thus $a(y)=A(z_*,y)$ in Figure~\ref{fig:inverse}. The map $A$ is
real analytic under (S) and $C^2$ for $C^2$ fields.

By Section~\ref{sec:flow} replace $w$ by a single polynomial control
$p_{0,T}[\alpha_0T]$ with values in $\ri U$, sufficiently close in $L^1$
that $E_{\alpha_0T}(0,p_{0,T}[\alpha_0T])\in O_z$. With
\[
 Z(x)=E_{\alpha_0T}(x,p_{0,T}[\alpha_0T]),\qquad a_T(x,y)=A(Z(x),y)
\]
the composition is defined on an open neighborhood of a product of
closed balls of some positive radius. It gives exactness in
\eqref{eq:section}. Convexity and $0\in U$ ensure admissibility since
$0<a_{T,i}<1$. As the intervals are fixed, the controls are affine
functions of the amplitudes in $L^\infty$, which proves the asserted
regularity.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
    every node/.style={font=\small},
    flow/.style={->,line width=.8pt,inkblue},
    back/.style={->,line width=.8pt,dashed,rust},
    first/.style={->,line width=.8pt,teal}]
\foreach \y/\labelname in {2.45/{Reverse},1.2/{Return},-.05/{Section}}{
 \node[anchor=west] at (-.25,\y) {\labelname};
 \node at (4.55,\y) {$z_*$};
 \node at (8.25,\y) {$\cdots$};
}
\node at (11.95,2.45) {$0$};
\draw[back] (11.7,2.45)--node[above,text=black] {$a_n^*\check p_n$} (8.65,2.45);
\draw[back] (7.85,2.45)--node[above,text=black] {$a_1^*\check p_1$} (4.9,2.45);
\foreach \y in {1.2,-.05}{
 \node at (1.95,\y) {$0$};
 \draw[first] (2.18,\y)--node[above,text=black] {$w$} (4.2,\y);
}
\node at (11.95,1.2) {$0$};
\draw[flow] (4.9,1.2)--node[above,text=black] {$a_1^*p_1$} (7.85,1.2);
\draw[flow] (8.65,1.2)--node[above,text=black] {$a_n^*p_n$} (11.7,1.2);
\node at (11.95,-.05) {$y$};
\draw[flow] (4.9,-.05)--node[above,text=black] {$a_1(y)p_1$} (7.85,-.05);
\draw[flow] (8.65,-.05)--node[above,text=black] {$a_n(y)p_n$} (11.7,-.05);
\end{tikzpicture}
\caption{Reverse motion under $-F$ (dashed) and the two forward motions
using the same $w$, before polynomial approximation.}
\label{fig:inverse}
\end{figure}

\section{Counting references and placing the fixed control last}\label{sec:counts}

The interval lengths in Theorem~\ref{thm:selection} do not change with
the target. We first use this fact to minimize the two counts in
Definition~\ref{def:regular}. We then give a second construction for
which only the lengths of constant arcs change.

\subsection{The exact count}\label{sec:sharp}
The upper bound uses constant time dilations. For the lower bound it
is important to retain all dilations and all possible returns.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
\textbf{Sufficiency.}
Set $x=0$ in \eqref{eq:section}. Split the ordered list of $n+1$
intervals into at most $k$ consecutive groups of at most $b$ intervals
each. Take $h_i$ equal to the total length of group $i$ and
$\lambda_i\equiv1$. For an interval in that group, take the corresponding
profile at its physical length, place it on its own interval in
$[0,h_i]$, and extend by zero to the rest of the group. This is one
reference $v_{ij}$, with $\norm{v_{ij}}_\infty\le V$. Its coefficient
is one for the first interval and $a_{T,l}(0,y)$ for interval $l$,
$1\le l\le n$. Use zero references and empty pieces as needed.

Disjoint supports give \eqref{eq:reg}, and the durations sum to $T$.
The parameter domain $\clB_{\rho(T)}\subset\R^n$ has nonempty interior.
Every coefficient extends $C^2$ to a neighborhood, so compactness
gives $S(\Xi_T)<\infty$. Continuity into $L^1$ follows already from
continuity into $L^\infty$. With fixed proportions and grouping,
the supports and time rescalings within each normalized group are
independent of $T$. Only the reference containing $p_{0,T}$ can change
with $T$ under (S).

\textbf{Necessity.}
Use the linear system in $\R^n$ with $m=n+1$,
\begin{equation}\label{eq:simplex}
 U=\left\{u\in\R^{n+1}: u_j\ge0,\ \sum_j u_j\le1\right\},
 \qquad \dot z=Au,\qquad (Au)_i=u_i-u_{n+1}.
\end{equation}
It is STLC. For example $A$ is onto and sends the interior point
with all entries $1/(2(n+1))$ to zero, so constant inputs suffice.
At any $T>0$, consider a regular section on the closed ball
$\clB_\rho$ about zero, with $\rho>0$.
Let $B$ be the matrix with $kb$ columns $\int_0^{h_i}v_{ij}(s)\dd s$
and set $d_{ij}(y)=\lambda_i(y)\theta_{ij}(y)$. Changing variables
on each piece, including zero-length pieces by the zero convention, gives
\[
 Bd(y)=\int_0^T\Xi_T(y)(s)\dd s\ \in\R^{n+1}_{\ge0},
 \qquad ABd(y)=y .
\]
Thus $\rank(AB)=n$. If $kb=n$, then $d(y)=(AB)^{-1}y$, so $Bd(y)$
is linear and nonnegative on a centered ball. Evaluating at $y$ and
$-y$ gives $Bd(y)=0$ throughout the ball, a contradiction.
This proves \eqref{eq:kb} and the assertion for $k=b=P$.
\end{proof}

In every dimension $n\ge3$ the extra scalar coordinate is needed
even for a centered cube. A nonlinear endpoint gives the obstruction.

\begin{example}\label{ex:cube}
Take $(x,z)\in\R^{n-1}\times\R$ and
\begin{equation}\label{eq:heis}
 \dot x=u,\qquad \dot z=x_1u_2,\qquad u\in[-1,1]^{n-1}.
\end{equation}
An axis-parallel square in the first two coordinates starting and ending
at zero gives either sign of its area in $z$. Follow it by motions along
the coordinate axes, setting $x_2$ before $x_1$ to avoid further change
in $z$. The time needed is at most $4\sqrt{|z|}+\sum_i|x_i|$, so the
system is STLC.

For any data of Definition~\ref{def:regular} the endpoint is a function
$H(d)$ of the same $kb$ products $d_{ij}=\lambda_i\theta_{ij}$.
Indeed in reference time the equations on piece $i$ are
\eqref{eq:heis} with input $\sum_j d_{ij}v_{ij}$. This also holds for
an empty piece, with zero motion. The $x$ components of $H$ are linear
and its $z$ component is homogeneous quadratic. At any return $d_*$,
$H(t d_*)=0$ for all real $t$ as a polynomial identity. If $d_*\ne0$,
then $DH(d_*)d_*=0$, and at $d_*=0$ the last row of $DH$ vanishes.
In both cases $kb\le n$ is incompatible with
$DH(d(0))Dd(0)=I$. This obstruction uses the smooth parameter
requirement at the center.
\end{example}

\subsection{A word of constant values followed by one fixed control}\label{sec:tail}
Boarotto \cite[Theorem A and Proposition 6.2]{Bo} places the fixed
control after the variable arcs and uses a ray of full duration rank.
The qualitative version below allows any prescribed finite alphabet
that affinely spans the control set. For the classical use of $n$
positive durations under the Lie rank condition, see the proof of
Krener's accessibility theorem in \cite[Theorem 3.7 and Remark 3.9]{BPS}.

\begin{corollary}\label{cor:word}
Assume (S) and STLC. Let $\mathcal V\subset U$ be finite with
$\operatorname{aff}\mathcal V=\operatorname{aff}U$. There are
$v_1,\ldots,v_n\in\mathcal V$ independent of $T$ such that, for each
sufficiently small $T>0$, there is one $\nu_T\in\cU_{T/2}$ and
an exact section
\begin{equation}\label{eq:duration}
 0_{T/2-\sum_{i=1}^n\tau_i(y)}
 * (v_1)_{\tau_1(y)}*\cdots*(v_n)_{\tau_n(y)}*\nu_T
\end{equation}
on some closed ball of positive radius. Subscripts on constant controls
denote durations. The $\tau_i$ are positive and real analytic on a
neighborhood of the ball, with $\sum_i\tau_i<T/4$.
\end{corollary}

\begin{proof}
We first prove that a forward word of $n$ letters in $\mathcal V$ has
invertible duration derivative somewhere at short positive times.
Choose $\delta>0$ small enough that every finite word with signed durations
$t_i$ satisfying $\sum_i|t_i|<\delta$ stays in the analytic chart. For each $j$, let
$r_j$ be the maximum rank for forward words of $j$ letters in
$\mathcal V$ at positive durations of sum less than $\delta$, with
$r_0=0$. These ranks are nondecreasing by appending a letter and
letting its duration tend to zero.

If $r_n<n$ there is $j<n$ with $r_j=r_{j+1}=r<n$. At a point attaining
$r_j$ the word has locally constant rank, so its local image is an
$r$-dimensional patch. Appending one letter at time zero shows that
each alphabet field is tangent to this patch, as in \eqref{eq:append}.
By affinity this holds for every $F(\cdot,u)$ with $u\in U$, and also for
its negative. Append any fixed finite list of reverse fields. Their flows
preserve the patch locally, so the extended word has rank at most $r$
for parameters close to the chosen durations and new durations close to
zero. Every $(r+1)$-minor is analytic on the connected domain where the
sum of absolute durations is less than $\delta$. It vanishes throughout
that domain. Setting the original durations equal to zero shows that
every such reverse word has rank at most $r$, against
Lemma~\ref{lem:word}. The same argument for $j=0$ uses the point
$\{0\}$ as patch.

Take a forward word with $r_n=n$ and duration map $\Psi_+$.
On the ray through a full-rank parameter its determinant remains nonzero
for all sufficiently small positive scales, by analyticity.
For a given $T$, choose a point $\tau^*$ on that ray with
$\sum_i\tau_i^*<T/4$ and $\Psi_+(\tau^*)$ in the ball of
Theorem~\ref{thm:selection} at time $T/2$. Choose $\nu_T$ by that
theorem to take $\Psi_+(\tau^*)$ to zero. The map
$\tau\mapsto E_{T/2}(\Psi_+(\tau),\nu_T)$ has invertible derivative
at $\tau^*$ by Lemma~\ref{lem:flow}. Its local analytic inverse,
restricted to a small closed ball, gives \eqref{eq:duration}.
For the wait and the constant arcs take reference durations $T$
and dilations equal to the displayed lengths divided by $T$.
The tail has reference duration $T/2$ and dilation one.
Only one reference per piece is used. Translations of the constant
arcs with continuous switching times are continuous in $L^1$, and
the tail always starts at $T/2$.
\end{proof}

\section{Bounds in terms of the available radius}\label{sec:quant}

We estimate the cost of inversion in terms of the radius reachable
during the first interval in \eqref{eq:section}, however small that
radius is. We also replace the references of a whole group by
polynomials, allowing one piece with no internal jumps.

\begin{theorem}\label{thm:quant}
Assume (S) and STLC, and fix the proportions in
Theorem~\ref{thm:selection}. There are an integer $\nu\ge1$ and
constants $\eta,C>0$ such that, for every sufficiently small $T>0$
and every $0<r\le T$ with $B_r\subset A_{\alpha_0T}$, we can take
\begin{equation}\label{eq:cost}
 \rho=\eta r^{2\nu+1},\qquad
 S(\Xi_T)\le C r^{-3\nu},\qquad
 \deg p_{0,T}\le C r^{-4\nu-2}
\end{equation}
in \eqref{eq:section}. The size bound holds also on the product of
the two closed balls. Alternatively, for any $k,b$ satisfying
\eqref{eq:kb}, the same radius and size bounds hold with $k$ pieces
and $b$ references per piece, each reference polynomial on its
whole piece of degree at most $C r^{-4\nu-2}$.
\end{theorem}

The alternative with polynomial references throughout each group
allows all their coefficients in time to depend on $T$.
The exponents in \eqref{eq:cost} need not be optimal.

\subsection{Uniform approximation of the endpoint}\label{sec:approx}
We cannot estimate the $L^1$ approximation rate of an arbitrary bounded
input by its norm alone. For an affine system we can estimate the effect
of an approximation using its primitive.

\begin{lemma}\label{lem:approx}
On a fixed partition of $[0,T]$ into at most $n+1$ intervals consider
an input $w_0+\sum_{i=1}^n a_i w_i$, $0\le a_i\le1$, with each $w_i$
bounded by $V$. Assume the input is admissible on the whole cube.
On any of the intervals one may simultaneously replace the restrictions
of all the $w_i$ by polynomials of degree at most $N$, preserving the
bounds and admissibility. For $N\ge1$ and $T$ small, the change in
the endpoint and its first derivatives in $(x,a)$ is at most
$C N^{-1/2}$ uniformly on the cube and for initial states $x$ near
zero. The second derivatives are bounded independently of $N,T$
and of the input.
\end{lemma}

\begin{proof}
On a normalized interval take the derivative of the Bernstein polynomial
of degree $N+1$ of the primitive $P(s)=\int_0^s w(t)\dd t$. Explicitly
this is the Bernstein--Kantorovich operator
\[
 K_N w(s)=\sum_{j=0}^N \binom Nj s^j(1-s)^{N-j}
   (N+1)\int_{j/(N+1)}^{(j+1)/(N+1)} w(t)\dd t .
\]
The formula follows by differentiating the binomial weights.
The same operator acts on every $w_i$, so by linearity the new input
at each $a$ is a convex average of the old input at that $a$.
A reference vanishing on the whole interval stays zero there.
For a binomial random variable
$B$ of parameters $N+1,s$, the primitive of $K_N w$ is
$\mathbb E P(B/(N+1))$. By the variance formula,
\[
 \left|\int_0^s(K_N w-w)(t)\dd t\right|
 \le V\,\mathbb E\left|B/(N+1)-s\right|
 \le V/(2\sqrt{N+1}).
\]
The primitive difference vanishes at the right end. Returning to
physical time therefore gives a uniform primitive error at most
$VT/(2\sqrt{N+1})$ for each $w_i$.

To estimate the endpoint, include the state derivatives in the
equation. With $u=w_0+\sum_i a_i w_i$, $Y=D_x z$ and
$Z_i=\partial_{a_i} z$, the added equations are
\[
 Y'=D_zF(z,u)Y,\quad
 Z_i'=D_zF(z,u)Z_i+G(z)w_i,\quad Y(0)=I,\quad Z_i(0)=0 .
\]
The extended equation is affine in the entries of the $w_i$.
On the time interval in question the extended states and their time
derivatives are uniformly bounded by the equations and Gronwall's
inequality. Thus each coefficient $C(t)$ of an input entry along the
old trajectory is bounded and Lipschitz with uniform constants.
For the primitive difference $P_*$ of this entry, integration by parts
gives, uniformly in $s\le T$,
\[
 \left|\int_0^s C(t)P_*'(t)\dd t\right|
 \le (\norm C_\infty+T\norm{C'}_\infty)\norm{P_*}_\infty .
\]
Subtracting the two integral equations and using Gronwall proves the
$C^1$ estimate. One more parameter differentiation gives linear
equations with bounded forcing terms, hence the uniform second
derivative bound.
\end{proof}

\subsection{Choosing amplitudes and a ball}\label{sec:invert}
We retain the fixed profiles of Lemma~\ref{lem:common}. The two
variables in its determinant allow an explicit choice of the amplitude
as a function of $r$.

\begin{proof}[Proof of Theorem~\ref{thm:quant}]
Since $\Delta(T,c)$ in \eqref{eq:det} is a nonzero analytic
germ at $(0,0)$, we may write
\begin{equation}\label{eq:order}
 \Delta(T,c)=c^j\big(T^p b(T)+c D(T,c)\big),\qquad b(0)\ne0 ,
\end{equation}
with analytic $b,D$. Here $j$ is the first power of $c$ with
coefficient not identically zero, and $p\ge1$ is the vanishing order
of that coefficient since $R_0(a)=0$. Set
\[
 c=r^{p+1},\qquad \nu=p+j(p+1),\qquad a^*=c\mathbf 1 .
\]
Then $c/T^p\le r$ and \eqref{eq:order} gives
$|\Delta(T,c)|\ge c_1 r^\nu$ for some $c_1>0$. By comparison with
zero input, $|R_T(a^*)|\le CTc<r$ for small $T$.

Fix a first control $w$ reaching $R_T(a^*)$ at time $\alpha_0T$
and let $L(x,a)$ be the full forward endpoint with this prefix and
the remaining inputs from \eqref{eq:section} at amplitudes $a$.
By \eqref{eq:key} and the uniform bounds for state derivatives and
their inverses,
\[
 L(0,a^*)=0,\qquad J=D_aL(0,a^*),\qquad
 \norm{J^{-1}}\le C r^{-\nu}.
\]
Here the cofactors of $D_aR_T(a^*)$ are bounded independently of $T$.

Extend the $n+1$ inputs by zero off their respective intervals.
For \eqref{eq:section}, apply Lemma~\ref{lem:approx} only on the first
interval. For polynomial references throughout, apply it on each
nonempty group in the proof of Theorem~\ref{thm:count}. Only the
references assigned to a group can then be nonzero there, and the
coefficient functions are still $1,a_1,\ldots,a_n$. Fix $\eta>0$
small. Taking $N=\lceil C_0 r^{-4\nu-2}\rceil$ for sufficiently
large $C_0$ gives an endpoint $\widetilde L$ with
\[
 \norm{\widetilde L-L}_{C^1}\le \eta r^{2\nu+1},\qquad
 \norm{D^2\widetilde L}\le C .
\]

For $|x|,|y|\le\eta r^{2\nu+1}$ use the map
\[
 a\longmapsto a-J^{-1}(\widetilde L(x,a)-y)
\]
on $|a-a^*|\le s=r^{\nu+1}/2$. This ball lies in $(0,1)^n$ since
$\nu\ge p$. The derivative norm is at most
$Cr^{-\nu}(s+2\eta r^{2\nu+1})<1/2$ for small $T$. The center moves
by at most $C\eta r^{\nu+1}<s/2$ if $\eta$ is sufficiently small.
The fixed point lies in the interior and is unique there.
These strict inequalities persist on a neighborhood of the product
of closed balls. Since $\norm{(D_a\widetilde L)^{-1}}\le C r^{-\nu}$
there at the solutions, the implicit function theorem gives analytic
amplitudes, and two differentiations give
\[
 \norm{Da}\le C r^{-\nu},\qquad
 \norm{D^2a}\le C r^{-\nu}(1+\norm{Da})^2\le C r^{-3\nu}.
\]
This proves \eqref{eq:cost} and its grouped version.
\end{proof}

\section{Dependence on the horizon in Jin's system}\label{sec:jin}

Theorem~\ref{thm:selection} leaves one profile to be chosen anew at each
horizon. Can it also be taken from a fixed finite-dimensional space
after time normalization? How large must the derivatives of a selection
be if the counts stay bounded? We answer both questions for the example
that motivated Question~(11).

\subsection{Restrictions on a section}\label{sec:space}
Consider Jin's polynomial system \cite[Theorem 1]{Jin}
\begin{equation}\label{eq:jin}
\begin{gathered}
 \dot x_1=u,\qquad \dot x_2=x_1,\qquad \dot x_3=x_2,\qquad \dot x_5=v,\\
 \dot x_4=x_1^2x_3^2-\big(\tfrac19+x_5^2\big)x_2^4,\qquad |u|,|v|\le1 .
\end{gathered}
\end{equation}
Here the initial state is zero. The quartic expression comes from
\cite[Proposition 1.21 and \S6]{BM}. Jin proved STLC and failure of
(PB). Boarotto \cite[Theorems 10.3, 10.5 and 10.8]{Bo} gives a
six-piece regular section, obtains the logarithmic order of the inradius
and counts constant vertex arcs.

The normalized profile on an interval $[t,t+h]$, $h>0$, is
$s\mapsto (u,v)(t+hs)$ on $[0,1]$. If all normalized references in
Definition~\ref{def:regular} belong to a linear space $W$, so does the
normalized control on each nonempty piece for every choice of dilations.
We first fix $W$ independently of $T$. We then lift this restriction
and estimate the size of sections on arbitrarily small balls about zero.

\begin{theorem}\label{thm:fixed}
For \eqref{eq:jin} the following assertions hold with positive absolute
constants $c,C$ except where dependence on $W$ is indicated.
\begin{enumerate}
\item For each finite-dimensional $W\subset L^\infty(0,1;\R^2)$ there
is $c_W>0$ such that any trajectory reaching $-r e_4$, $r>0$, at time
$0<T\le1$ in $K$ pieces with normalized profiles in $W$ has $K\ge c_W/T$.
There is a fixed finite list of normalized references giving exact
regular sections with at most $C/T$ pieces for all small $T>0$.
\item Suppose a trajectory reaches $-r e_4$, $r>0$, at time
$0<T\le1$ and $u$ is polynomial of degree at most $D_i$ on each of
$K$ successive intervals. Then
\begin{equation}\label{eq:degrees}
 \sum_{i=1}^K\log(D_i+2)\ge c/T .
\end{equation}
There are exact regular sections on positive-radius balls with one
piece and six polynomial references of degree at most $\exp(C/T)$
for all small $T>0$.
\item For arbitrary references, every exact regular section $\Xi$ on
a centered ball of positive radius with the data of
Definition~\ref{def:regular} satisfies, for all sufficiently small $T$,
\begin{equation}\label{eq:sizelow}
 (k+b)V S(\Xi)\ \ge\ c\,T^{-9}\exp(1/(6T)).
\end{equation}
There are such sections with $k=3$, $b=2$, $V=\sqrt2$ and
$S(\Xi)\le \exp(C/T)$. Only one of the six normalized references
needs to depend on $T$.
\end{enumerate}
\end{theorem}

Fix $P\ge3$ and $V=\sqrt2$. Over all exact regular sections on
positive-radius balls about zero with $k=b=P$, the infimum of $\log S$
has order $1/T$. Among those with polynomial references, the infimum
of $\log(D_{\max}+2)$ has the same order, where $D_{\max}$ is the
largest reference degree. Indeed positive time dilation preserves
polynomial degree, and Theorem~\ref{thm:quant} allows grouping into
three pieces with two references each. In both statements the radius
can be arbitrarily small. Section~\ref{sec:geometric} supplies the
reachable ball and proves the upper bounds.

\subsection{The height along a return}\label{sec:mass}
To keep track of derivatives, rescale time to $s=t/T$ and set
\[
 X_i(s)=x_i(Ts)/T^i\quad (1\le i\le3),\qquad
 g(s)=x_5(Ts)/T,\qquad Z(s)=x_4(Ts)/T^9 .
\]
Write $f=X_3$ and $p=f'=X_2$. Then $p'=X_1$, $f'''(s)=u(Ts)$,
$g'(s)=v(Ts)$ and
\begin{equation}\label{eq:height}
 Z'=L_T(X_1,p,f,g)=X_1^2 f^2-\big(\tfrac19+T^2g^2\big)p^4 .
\end{equation}
At an endpoint $-r e_4$, now including $r=0$, the functions
$f,p,f'',g$ vanish at both ends. Put
\[
 q=ff''+\tfrac13p^2,\qquad
 E(f)=\int_0^1 q^2\dd s,\qquad Q(f)=\int_0^1p^4\dd s,\qquad J=f p^3 .
\]
We use the identity of \cite[Lemma 2]{Jin}, \cite[Lemma 9.1]{Bo}
in its differential form
\begin{equation}\label{eq:flux}
 J'=3qp^2,\qquad q^2=(ff'')^2-\tfrac19p^4+\tfrac29J' .
\end{equation}
Both equalities follow by expansion. Integration, $|g|\le1/2$ and
Cauchy--Schwarz give, with $E=E(f)$ and $Q=Q(f)$,
\begin{equation}\label{eq:small}
 -r/T^9=E-T^2\int_0^1g^2p^4\dd s,\qquad
 E\le\tfrac14 T^2 Q,\qquad
 \norm{J}_\infty\le\int_0^1|J'|\dd s\le3\sqrt{EQ}\le\tfrac32 T Q .
\end{equation}

\subsection{A local estimate with boundary terms}\label{sec:spacebound}
To use \eqref{eq:small} on each piece we need a form of the logarithmic
estimate of \cite[Lemma 2]{Jin} and \cite[Lemma 9.6]{Bo} that allows
nonzero boundary data. Only the first two derivatives enter the
logarithm. This will allow arbitrary constants of integration when
we rescale a piece.

\begin{lemma}\label{lem:mass}
For $F\in C^2([0,1])$ put $p=F'$, $J=Fp^3$,
$M=\max(\norm p_\infty,\norm{p'}_\infty)$ and $Q=\int_0^1 p^4\dd s$.
If $Q>0$, then
\begin{equation}\label{eq:mass}
 \frac Q2\le \log\big(1+20 M^4/Q\big)
  \left(|J(1)|+\int_0^1|J'|\dd s\right).
\end{equation}
\end{lemma}

\begin{proof}
Take $d=Q/(20M^3)$. Integration by parts gives
\begin{align*}
 \int_0^1\frac{d^2}{d^2+F^2}p^4\dd s
 &=[d\arctan(F/d)p^3]_0^1
    -3\int_0^1 d\arctan(F/d)p^2p'\dd s\\
 &\le \tfrac{5\pi}{2} dM^3<Q/2.
\end{align*}
Write $L(s)=\tfrac12\log(d^2+F(s)^2)$. Since
$|F(s)-F(0)|\le M$, the triangle inequality for the vectors
$(d,F(s))$ and $(d,F(0))$ gives $|L(s)-L(0)|\le\log(1+M/d)$.
For the remaining integral we have
\[
 \frac Q2<\int_0^1\frac{F^2}{d^2+F^2}p^4\dd s
 =\int_0^1 L'J\dd s
 =(L(1)-L(0))J(1)-\int_0^1(L-L(0))J'\dd s .
\]
This yields \eqref{eq:mass}.
\end{proof}

\subsection{The number and degrees of the pieces}\label{sec:degree}
We apply Lemma~\ref{lem:mass} after rescaling to preserve $Q$ and $J$.
For a finite-dimensional subspace $D\subset C^1([0,1])$ let $A_D\ge1$
be a constant such that
\[
 \max(\norm w_\infty,\norm{w'}_\infty)\le A_D\norm w_4\qquad(w\in D).
\]
Such a constant exists by equivalence of norms.

\begin{proof}[Lower bounds in Theorem~\ref{thm:fixed}(1)--(2)]
\textbf{(1)}
Let $W_1$ be the space of first components of members of $W$ and
$I$ the integration operator from zero on $[0,1]$.
On a piece $[a,a+h]$ of positive length in normalized time set
\[
 F(s)=h^{-3/4} f(a+hs),\qquad F'(s)=h^{1/4}p(a+hs).
\]
Since $F'''(s)=h^{9/4}u(T(a+hs))$ a.e., we have
$F'\in D=\spn\{1,s\}+I^2W_1$ independently of $h$.
Moreover
\[
 \int_a^{a+h} p(t)^4\dd t=\int_0^1(F')^4\dd s,\qquad
 F(s)F'(s)^3=J(a+hs).
\]
The total variation on the piece is preserved as well.
By \eqref{eq:mass} the integral of $p^4$ on the piece is bounded by
\begin{equation}\label{eq:cell}
 2\log(1+20A_D^4)
   \left(|J(a+h)|+\int_a^{a+h}|J'(t)|\dd t\right)
 \le 6\log(1+20A_D^4)T Q
\end{equation}
by \eqref{eq:small}, including when the local integral vanishes.
Here $Q$ on the right is the global integral, positive since $r>0$.
Summing and dividing by $Q$ gives the stated bound.

\textbf{(2)}
On a piece with polynomial first input of degree at most $D_i$,
$F'$ has degree at most $m=D_i+2$. For this polynomial space one
can take $A_D=C(m+1)^4$. Indeed the cosine coefficients of
$w((1+\cos\theta)/2)$ have absolute value at most $2\norm w_\infty$
and vanish above $m$. Differentiating and using
$|\sin(j\theta)|\le j|\sin\theta|$ gives
$\norm{w'}_\infty\le C(m+1)^3\norm w_\infty$.
Thus $|w|$ is at least half its maximum on an interval of length
$c(m+1)^{-3}$, so
$\norm w_\infty\le C(m+1)^{3/4}\norm w_4$.
Substitution in \eqref{eq:cell} and summation prove
\eqref{eq:degrees}.
\end{proof}

\subsection{The size at the center}\label{sec:size}
On the entire return the initial conditions and $|f'''|\le1$ give
$\norm{f''}_\infty\le1$, $\norm p_\infty\le1/2$.
We also have $J(1)=0$. Thus for $Q>0$,
\eqref{eq:mass} and \eqref{eq:small} give
$\log(1+20/Q)\ge 1/(3T)$. For small $T$, also when $Q=0$,
\begin{equation}\label{eq:qexp}
 Q\le C\exp(-1/(3T)),\qquad r\le T^{11}Q/4 .
\end{equation}
This proves failure of (PB), since shorter motions allow initial waiting.
We need the estimate on $Q$ also for returns with $r=0$.

\begin{proof}[Lower bound in Theorem~\ref{thm:fixed}(3)]
Consider the center control of any such section. We evaluate
\eqref{eq:height} at its return and write $D L_T$ for the derivative
in the four normalized state variables. We claim that
\begin{equation}\label{eq:heightder}
 \norm{L_T}_\infty+\int_0^1|D L_T|\dd s\le C\sqrt Q .
\end{equation}
Indeed $\norm f_\infty\le Q^{1/4}$ by integration of $p$, and
$\norm p_\infty^5\le5Q$ by integration of $(p^5)'=5p^4 f''$.
Thus $\norm{L_T}_\infty\le C(Q^{1/2}+Q^{4/5})$. In $D L_T$
the derivative in $X_1$ is bounded by $2\norm f_\infty^2$.
For the derivative in $f$, use
\[
 \int_0^1 2|X_1^2 f|\dd s\le2\norm{X_1 f}_2
 =2\sqrt{E+Q/9}\le C\sqrt Q
\]
by \eqref{eq:flux}--\eqref{eq:small}. The other two derivatives have
integrals bounded by $C(Q^{3/4}+Q)$, proving \eqref{eq:heightder}
since $Q\le1$.

We differentiate in the physical target direction $e_4$ at zero,
denoting this derivative by $\delta$. Use the fixed reference intervals
of lengths $h_i/T$ in succession, with variable $\sigma$ on their
concatenation. On interval $i$, write $\lambda=\lambda_i$ and use
$u_i$ from \eqref{eq:reg} at the corresponding reference time
$T\sigma_{\rm loc}$, where $\sigma_{\rm loc}$ starts at zero on the
interval. The normalized state $X=(X_1,p,f,g)$ and height then solve
\[
 \frac{\mathrm d X}{\mathrm d\sigma}=
 \lambda\big((u_i)_1,X_1,p,(u_i)_2\big),\qquad
 \frac{\mathrm d Z}{\mathrm d\sigma}=\lambda L_T(X).
\]
This reparameterization also applies when $\lambda_i=0$. In particular
$\int\lambda\dd\sigma=1$, and integrals with weight $\lambda$ at the
center are integrals in the normalized time of \eqref{eq:heightder}.
From the definition of $S=S(\Xi)$,
\[
 \int|\delta\lambda|\dd\sigma\le k S,\qquad
 \int\lambda|\delta u_i|\dd\sigma\le b V S ,
\]
where the second integral uses the local expression on each interval.
The first four equations are successive integrals of bounded functions
on fixed intervals. Differentiating them gives
$\norm{\delta X}_\infty\le C(k+b)V S$, since each integration with
weight $\lambda$ has mass one. The derivative exists even for an
empty piece at the center. There is no differentiation of the profiles
in time.

Exactness gives $\delta Z_{\rm end}=T^{-9}$. Hence
\[
 T^{-9}\le k S\norm{L_T}_\infty+
       \norm{\delta X}_\infty\int_0^1 |D L_T|\dd s
 \le C(k+b)V S\sqrt Q .
\]
In particular $Q=0$ is impossible. Now \eqref{eq:qexp} proves
\eqref{eq:sizelow}.
\end{proof}

\subsection{One construction for the upper bounds}\label{sec:geometric}
We use the logarithmically modulated profile from
\cite[Lemma 9.3 and Theorem 10.3]{Bo} only for a fixed negative
displacement. A separate polynomial control produces a variable
positive displacement. This choice keeps all the dependence on $T$
of the normalized references in one of them.

For an integer $N\ge1$ put $A(r)=r^3(1-r)^3$ on $[0,1]$ and
\[
 F_N(s)=
 \begin{cases}
  s^{3/4} A(-\log s/N),&\e^{-N}\le s\le1,\\
  0,&0\le s<\e^{-N}.
 \end{cases}
\]
Both $A$ and $F_N$ have Lipschitz second derivatives and vanish
through order two at both endpoints, by the triple zeros of $A$.
With $r=-\log s/N$ and $\mathcal D=\frac34-N^{-1}\partial_r$,
we have on $[\e^{-N},1]$, almost everywhere for $j=3$,
\begin{equation}\label{eq:logder}
 F_N^{(j)}(s)=s^{3/4-j}
     \left(\prod_{i=0}^{j-1}(\mathcal D-i)\right) A(r)
     \qquad(1\le j\le3).
\end{equation}
In particular we can take
$M_N=C_*\e^{9N/4}>\norm{F_N'''}_\infty$ with an absolute $C_*$.
Changing variables in $Q,E$ gives
\begin{align*}
 Q_N:=Q(F_N)&=N\int_0^1(\mathcal D A)^4\dd r,\\
 E_N:=E(F_N)&=N\int_0^1
 \left(A(\mathcal D-1)\mathcal D A+\tfrac13(\mathcal D A)^2\right)^2\dd r .
\end{align*}
Thus $Q_N/N\to(3/4)^4\int_0^1 A^4\dd r>0$. The term independent
of $1/N$ cancels in the parentheses for $E_N$, so $E_N\le C/N$.

We divide normalized time into five stages of length $\ell=1/5$.
In a stage starting with $(X_1,p,f)=0$ and $g=\gamma$, let
$B=A$ or $F_N$, $M>\norm{B'''}_\infty$ and $|a|\le1$. With
$\xi\in[0,\ell]$ denoting local normalized time, take the inputs
$(a B'''(\xi/\ell)/M,0)$. Then $f=a\ell^3 B(\xi/\ell)/M$,
the triple returns to zero, and \eqref{eq:height} and
\eqref{eq:flux} give
\begin{equation}\label{eq:loop}
 \Delta Z=a^4\ell^9 M^{-4}\big(E(B)-T^2\gamma^2 Q(B)\big).
\end{equation}

Use $B=A$, $M=M_+=1+\norm{A'''}_\infty$ in the first stage with
amplitude $a$ to be chosen. This gives $\Delta Z=\kappa a^4$ with
$\kappa=\ell^9 E(A)/M_+^4>0$. Indeed $E(A)=0$ would imply
$A(A')^3\equiv0$ by \eqref{eq:flux}, which fails on $(0,1/2)$.
The second stage uses $(0,1)$ to reach $g=\ell$.
In the third stage take $B=F_N$, $M=M_N$, amplitude one and
$N=\lceil C_0/T\rceil$. Choose $C_0$ so large that
$E_N\le T^2\ell^2 Q_N/2$ for all small $T$, using $E_N/Q_N=O(N^{-2})$.
This gives $\Delta Z=-d_T$, where
\begin{equation}\label{eq:depth}
 d_T=\ell^9 M_N^{-4}(T^2\ell^2 Q_N-E_N),\qquad
 cT\e^{-9N}\le d_T\le CT\e^{-9N}.
\end{equation}
The fourth stage uses $(0,-1)$ to return $g$ to zero.
Both changes of $g$ leave $Z$ unchanged.

Divide the last stage into thirds of length $h=\ell/3$ and use
$(\beta_1,0)$, $(\beta_2,0)$, $(\beta_3,\beta_4)$ in that order.
The terminal $(X_1,p,f,g)$ is $B_*\beta$, with
\[
 B_*=\begin{pmatrix}
 h&h&h&0\\
 5h^2/2&3h^2/2&h^2/2&0\\
 19h^3/6&7h^3/6&h^3/6&0\\
 0&0&0&h
 \end{pmatrix},\qquad \det B_*=-h^7.
\]
The first three rows are integrals over the thirds against
$1,\ell-\xi,(\ell-\xi)^2/2$.
Write $H_T(\beta)$ for the change in $Z$ on this stage. By
\eqref{eq:height} it is a sum of homogeneous polynomials of degrees
four and six, with uniformly bounded coefficients for $0<T\le1$.

For a physical target $y$ choose
\begin{equation}\label{eq:explicit}
 \beta=B_*^{-1}(y_1/T,y_2/T^2,y_3/T^3,y_5/T)^{\mathsf t},
 \qquad
 a=\left(\frac{d_T+y_4/T^9-H_T(\beta)}{\kappa}\right)^{1/4}.
\end{equation}
On $|y|\le\eta T^9 d_T$ with a fixed sufficiently small $\eta>0$,
we have $|\beta|\le C\eta T^6 d_T$, and the numerator lies between
$d_T/2$ and $2d_T$ for small $T$. Thus the inputs are admissible,
the coefficients are analytic on a neighborhood of the ball, and
\eqref{eq:explicit} gives terminal state $y$. In particular the system
is STLC.

Figure~\ref{fig:stages} compares the two partitions of this control used
in Theorem~\ref{thm:fixed}(1) and (3). In part (1) the third stage
contributes one zero interval and $N$ geometric cells.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.82cm,y=1cm,every node/.style={font=\small}]
\node[anchor=east] at (-.2,.94) {Stage};
\node[anchor=east] at (-.2,.32) {(1) Pieces};
\node[anchor=east] at (-.2,-.66) {(3) Coefficients};
\fill[teal!13] (6,0) rectangle (9,.64);
\draw[line width=.5pt] (0,0) rectangle (15,.64);
\foreach \x in {3,6,9,12,13,14}
  \draw[line width=.5pt] (\x,0) -- (\x,.64);
\foreach \x/\stage/\pieces in
  {1.5/1/1,4.5/2/1,7.5/3/{1+N},10.5/4/1,12.5/5a/1,13.5/5b/1,14.5/5c/1}{
  \node at (\x,.94) {\stage};
  \node at (\x,.32) {$\pieces$};
}
\foreach \lo/\hi/\mid in {0/12/6,12/14/12.85,14/15/14.6}
  \draw[line width=.75pt,inkblue]
    (\lo+.05,-.10) -- (\lo+.05,-.25) -- (\mid-.10,-.25)
    -- (\mid,-.35) -- (\mid+.10,-.25) -- (\hi-.05,-.25) -- (\hi-.05,-.10);
\node at (6,-.66) {$(a,1)$};
\node at (12.85,-.66) {$(\beta_1,\beta_2)$};
\node at (14.6,-.66) {$(\beta_3,\beta_4)$};
\end{tikzpicture}
\caption{The $N+7$ pieces in (1) and the three pairs of coefficients
in (3). The labels 5a--5c mark the thirds of stage five.}
\label{fig:stages}
\end{figure}

\begin{proof}[Upper bounds in Theorem~\ref{thm:fixed}]
\textbf{(1)}
Subdivide the third stage, in the argument $s$ of $F_N$, into the
initial zero interval and $N$ cells $[\e^{-j-1},\e^{-j}]$,
$0\le j<N$. By \eqref{eq:logder}, for almost every $s$ in these
cells we have $F_N'''(s)=s^{-9/4}P_N(\log s)$ with $P_N$ a polynomial
of degree at most six. Substitution of $s=\e^{-j-1}(1+(\e-1)w)$ gives a
linear combination of the seven functions
\[
 w\longmapsto(1+(\e-1)w)^{-9/4}\big(\log(1+(\e-1)w)\big)^i,
 \qquad 0\le i\le6,\quad 0\le w\le1 .
\]
Use these in the first component, together with $A'''/M_+$ there
and the two constant coordinate vectors, as a fixed list of normalized
references. All have norm at most one. With the other stages and three
final thirds this gives $N+7$ pieces, at most seven references per piece
and all dilations one. Physical lengths are $T$ times the corresponding
normalized lengths. The coefficients depending on $y$ are just those in
\eqref{eq:explicit}, so the size is finite.

\textbf{(2)}
By \eqref{eq:depth}--\eqref{eq:explicit} the reachable ball at time
$T/2$ has radius at least $\exp(-C_1/T)$ for some constant $C_1$ and
all sufficiently small $T$. Use Theorem~\ref{thm:quant} with
$\alpha_0=1/2$, $r=\exp(-C_1/T)$, $k=1$ and $b=6$. This gives the
claimed polynomial references.

\textbf{(3)}
Group the first four stages into one piece with two references.
One is the first stage at unit amplitude, extended by zero. The other
is the fixed control of stages two to four, extended by zero on the
first. Only the latter reference depends on $T$ in normalized time.
The next piece consists of the first two thirds of stage five, with
the first coordinate vector restricted to each third as its two
references. The last piece uses the two constant coordinate vectors.
The dilations are again one. The six coefficients are
$a,1,\beta_1,\beta_2,\beta_3,\beta_4$.

By \eqref{eq:explicit}, $\norm{D\beta}\le CT^{-3}$, $D^2\beta=0$.
The first two derivatives of the numerator for $a$ are bounded by
$CT^{-9}$ and $CT^{-6}$, respectively. Differentiating the fourth root
gives
\[
 \norm{Da}\le C T^{-9}d_T^{-3/4},\qquad
 \norm{D^2a}\le C T^{-18}d_T^{-7/4}.
\]
Consequently $S(\Xi_T)\le \exp(C/T)$ by \eqref{eq:depth}.
\end{proof}

\section*{Use of AI}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}